\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor}
\definecolor{ink}{RGB}{17,68,97}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Survivor collisions and short distances under uniform leaf deletion},pdfauthor={Xiao Yichen}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\col}{\mathcal C}
\DeclareMathOperator{\Bin}{Bin}
\title{Survivor collisions and short distances under uniform leaf deletion}
\author{Xiao Yichen}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
\begin{center}
{\LARGE\bfseries\color{ink}Survivor collisions and short distances\\[2pt]under uniform leaf deletion\par}
\medskip
\textit{\@author}
\end{center}%
}
\makeatother
\begin{document}
\maketitle
\thispagestyle{fancy}
\begin{abstract}
Delete a uniformly chosen leaf of a finite tree repeatedly until one vertex survives.
We disprove the conjecture that the path minimizes the probability that two independent survivors coincide. A spider with 324 arms gives an explicit counterexample.
For every sufficiently large number of edges $N$, a suitable spider has collision probability $O((\log N/N)^{2/3})$, whereas the path has order $N^{-1/2}$.
More generally, for any positive integer sequence $K=o(\sqrt N)$ one can choose a single tree at each order on which the probability of distance less than $k$ is a vanishing fraction of the corresponding path probability, uniformly for $1\le k\le K$.
We obtain matching bounds for the best such ratio and the minimum collision probability within the class of spiders whose arm lengths differ by at most one.
The proof extracts an independent negative binomial component from the number of deletions along a distinguished arm and bounds its point masses on a truncated event. A complementary estimate uses the second largest of independent gamma completion times.
\end{abstract}

\section{Two independent survivors}

For a tree $T$ with $N$ edges let $\pi_T$ be the law of the last vertex after successive uniform leaf deletions. Each step makes a fresh uniform choice among all current leaves.
For independent $U,V$ of law $\pi_T$, let
\[
 H_T(k)=\Pr\{d_T(U,V)<k\},\qquad
 \col(T)=H_T(1)=\sum_{v\in T}\pi_T(v)^2 .
\]
Write $P$ for the path $P_{N+1}$ of the same order.
Drake~\cite{drake} asked whether $H_T(k)>H_P(k)$ for every non-path on $N+1\ge4$ vertices and every integer $1\le k\le N$. This is the complement form of the proposed strict inequality for the upper tail. Even the collision case fails.

A spider consists of $r\ge3$ paths, or arms, sharing only a common endpoint $o$ called the hub. Arm lengths count edges. We call the spider balanced if its longest and shortest lengths differ by at most one.

\begin{theorem}[Explicit counterexample, cf.~\cite{proof}]\label{th:finite}
Let $T$ have $324$ arms of length $2\,250\,000$ each. With $N=729\,000\,000$,
\[
 \col(T)\le \frac{217}{10\,546\,875}
 < \frac{1}{48\,600} < \col(P).
\]
\end{theorem}

\begin{theorem}[Balanced spiders]\label{th:large}
For every sufficiently large $N$ there exists a balanced spider on $N+1$ vertices satisfying
\[
 \col(T)=O\big((\log N/N)^{2/3}\big).
\]
For any sequence of integers $1\le K=K(N)=o(\sqrt N)$ put $t=\sqrt N/K$. There are balanced spiders $T=T(N,K)$ with $N$ edges for which
\[
 \max_{1\le k\le K}\frac{H_T(k)}{H_P(k)}
 = O\big(t^{-1/3}(\log t)^{2/3}\big)=o(1).
\]
For an explicit range, the balanced spider on $324$ arms satisfies $H_T(k)<H_P(k)$ whenever $N\ge 10^{10}$ and $1\le k\le\sqrt N/100\,000$.
\end{theorem}

\noindent The choice of tree for the ratio bound can depend on $K$. The first estimate is an upper bound for the minimum collision probability. The general lower bound $1/(N+1)$ follows from Cauchy--Schwarz. Section~\ref{sec:sharp} proves that both orders of magnitude are optimal among balanced spiders. The minimum over all trees and the smallest counterexample remain undetermined.

\paragraph{Background and provenance.}
Randomized elections on trees have a substantial literature~\cite{ms,msz,marsz}. With $\ell$ leaves and independent exponential clocks of common rate $\lambda$, each leaf wins the race with probability $\lambda/(\ell\lambda)=1/\ell$. Memorylessness restores the same rule after deletion, with a fresh clock for any new leaf. See \cite[pp.~45--46, Proposition~2 and Remark~3]{msz}. Transferring weights to make the final election fair changes those rates. General random delays and individual election probabilities are studied in~\cite{marsz}. Our question concerns the distribution of the distance between two independent winners under the equal-rate rule.

The fixed example, the idea of a common convolution and the strict collision comparison appear in the project's public proof and Lean development~\cite{proof}. We give a probabilistic factorization and a conditional exponential-moment estimate that also handle unequal lengths. Section~\ref{sec:large} uses these estimates for the additional assertions in Theorem~\ref{th:large}. All logarithms are natural.

For comparison, consider the unweighted distance question
in~\cite{drake} and the distance sequences of~\cite{cd}. For two
independent uniform vertices the path does minimize the probability
of distance below $k$. To see this, count unordered pairs of distinct
vertices with distance below $k$. A leaf has at least
$\min\{k-1,N\}$ other vertices within distance $k-1$, by following a
longest path from it or taking all vertices if none is that far away.
An endpoint of the path attains this bound. Deleting a leaf preserves
distances among remaining vertices, so induction on the order proves
the claim. Diagonal pairs contribute equally for all trees of the same
order. Under the deletion law $\pi_T$, the survivor weights of the
remaining vertices generally change when a leaf is removed.

\section{The last remaining arm}

Let $c_i$ be the length of arm $i$, $c=\min_i c_i\ge1$, $C=\max_i c_i$, $\Delta=C-c\le1$, $q=r-1$, and $N=\sum_i c_i$. While two or more arms have positive length, precisely their outer endpoints are leaves. At each step one uniformly selected positive arm loses one edge. Stop this description at the first time just one arm remains positive, and denote its label and remaining length by $I$ and $D$.

\begin{lemma}\label{lem:cap}
Set
\[
 V_0=Cr/q,\qquad
 \beta=\frac{\Delta+\sqrt{2V_0\log r}}{C},\qquad
 B=\frac{\beta}{r(1-\Delta\beta)} .
\]
If $\Delta\beta<1$, then $\Pr\{I=i,D=d\}\le B$ for every $i$ and every $1\le d\le c_i$.
\end{lemma}

\begin{proof}
Fix $i$. Keep this arm permanently available in an auxiliary process, counting all its selections until all other arms have been exhausted. Call the count $Y$. Until arm $i$ is exhausted or wins, this process agrees with the real arm process. In particular,
\begin{equation}\label{eq:stop}
 \Pr\{I=i,D=c_i-x\}=\Pr\{Y=x\}\quad(0\le x<c_i).
\end{equation}
If $i$ is exhausted first among the last two arms, or any earlier, the auxiliary count is at least $c_i$.

\smallskip\noindent\emph{A common independent component.}
Condition on the ordered list of selections of arms other than $i$, of length $\ell=N-c_i$. Immediately before each such selection, suppose $m$ other arms are active. The probability of $h$ consecutive selections of $i$ and then a specified active arm is $(m+1)^{-h-1}$. Summing over $h\ge0$ gives $1/m$ for that arm. The joint probability factors over successive blocks, since the next active set depends only on the list. Thus, given the list, the counts in those blocks are independent with probability generating functions $g_m(z)=m/(m+1-z)$.
As $1\le m\le q$,
\[
 g_m(z)=g_q(z)\left(\frac m q +\Big(1-\frac m q\Big)g_m(z)\right).
\]
Each bracket is a probability generating function. The product of the $g_q$ factors is the same for every list. Averaging the remaining product gives a probability generating function, so we may represent $Y=X+W$ for independent nonnegative integer variables $X,W$ with
\[
 b_j=\Pr\{X=j\}=\binom{\ell+j-1}{j}(q/r)^\ell r^{-j}
 \qquad (j\ge0).
\]

\smallskip\noindent\emph{A truncated estimate.}
Put $b_{-1}=0$. Since $\ell\le qC$, for $1\le j<C$ we have
\[
 j b_j=\frac{\ell+j-1}{r} b_{j-1}\le Cb_{j-1}.
\]
Consequently $C(b_j-b_{j-1})\le(C-j)b_j$ also holds at $j=0$.
Sum this inequality up to $y<C$, then condition on $W$ and take $y=x-W$, interpreting negative indices and empty sums as zero. For $0\le x<c_i$ this yields
\begin{equation}\label{eq:trunc}
 C\Pr\{Y=x\}\le \E[(C-X)\ind_{\{Y\le x\}}]
 \le \E[(C-X)\ind_E],\qquad E=\{Y<c_i\}.
\end{equation}
Here $X\le Y<C$ on $E$, justifying the second inequality.

Write $p=\Pr(E)>0$ and $u=\E X=\ell/q\in[c,C]$. For $\lambda\ge0$,
\[
 L(\lambda)=\log\E e^{\lambda(u-X)}
  =\lambda u-\ell\log\left(1+\frac{1-e^{-\lambda}}q\right),
 \qquad
 L''(\lambda)=\frac{\ell r e^{-\lambda}}{(r-e^{-\lambda})^2}
 \le V_0 .
\]
As $L(0)=L'(0)=0$, we have $L(\lambda)\le V_0\lambda^2/2$. By Jensen's inequality applied conditionally on $E$, for $\lambda>0$,
\[
 p\, e^{\lambda\E[u-X\mid E]}
 \le \E[e^{\lambda(u-X)}\ind_E]\le e^{V_0\lambda^2/2}.
\]
Taking logarithms and minimizing $V_0\lambda/2+\log(1/p)/\lambda$ gives
\[
 \E[(C-X)\ind_E]\le p\big(\Delta+\sqrt{2V_0\log(1/p)}\big).
\]
The function $s\sqrt{\log(1/s)}$ is increasing on $(0,1/r]$ since $\log r>1/2$. For $p\ge1/r$ use $\log(1/p)\le\log r$ directly. Thus~\eqref{eq:trunc} gives
\begin{equation}\label{eq:local}
 \Pr\{Y=x\}\le\beta\max\{p,1/r\}\qquad (0\le x<c_i).
\end{equation}

\smallskip\noindent\emph{Balancing the lengths.}
Draw independent uniform labels from $\{1,\dots,r\}$ and ignore exhausted labels, always accepting $i$. This implements the auxiliary process. If all other lengths are reduced to $c$, the last required occurrence of another label arrives no later on the same sequence. The count of $i$ can only decrease. In the shortened process the probability of a count below $c$ is $1/r$ by~\eqref{eq:stop} and symmetry with all real lengths $c$. Hence $\Pr\{Y<c\}\le1/r$. There are at most $\Delta$ additional possible counts below $c_i$. By~\eqref{eq:local},
\[
 p\le 1/r+\Delta\beta\max\{p,1/r\}.
\]
It follows that $\max\{p,1/r\}\le1/[r(1-\Delta\beta)]$. Equations~\eqref{eq:local} and~\eqref{eq:stop} now give the assertion.
\end{proof}

\section{From arm lengths to survivor probabilities}

\begin{lemma}\label{lem:pair}
Under the hypotheses of Lemma~\ref{lem:cap}, the hub has mass at most $rB$ and every other vertex has mass at most $2B$. For every integer $k\ge1$,
\[
 H_T(k)\le ((2k-1)rB)^2+2(2k-1)B .
\]
\end{lemma}
\begin{proof}
Given $I=i,D=d$, the remaining path has $d$ edges. The $d$ endpoint choices are independent fair flips. Counting deletions from the hub side gives the final depth, of law $\Bin(d,1/2)$. Thus
\[
 \pi_T(o)\le rB\sum_{d\ge1}2^{-d}=rB,\qquad
 \pi_T(i,j)\le B\sum_{d\ge j}\binom dj 2^{-d}=2B
 \quad(j\ge1),
\]
where $(i,j)$ is the vertex at depth $j$ on arm $i$. The latter sum follows from the power series for $(1-z)^{-j-1}$.

If one vertex is the hub or the vertices lie on different arms, distance below $k$ forces both depths to be below $k$. The total mass of these shallow vertices is at most $rB+2r(k-1)B$, and the samples are independent. For two positive depths on the same arm, fix the first vertex. At most $2k-1$ possible second vertices on that arm are within distance $k-1$, each of mass at most $2B$. The union bound proves the claim.
\end{proof}

\begin{lemma}\label{lem:path}
For the path let $v_s=4^{-s}\binom{2s}s$. Then $\col(P)=v_N$, $v_N\ge1/(2\sqrt N)$ for $N\ge1$ and $v_N>5/(9\sqrt N)$ for $N\ge9$. For $1\le k\le N$,
\[
 H_P(k)\ge \frac{2k-1}{2\sqrt N}\left(1-\frac{(k-1)^2}{N}\right).
\]
\end{lemma}
\begin{proof}
The endpoint argument gives independent $\Bin(N,1/2)$ positions. Subtracting the second from the first and adding $N$ gives a $\Bin(2N,1/2)$ variable. In particular the zero difference has probability $v_N$. The sequence $\sqrt s\,v_s$ increases for $s\ge1$ since
\[
 \frac{(s+1)v_{s+1}^2}{s v_s^2}=1+\frac1{4s(s+1)}.
\]
Use $v_1=1/2$ and $3v_9=3\cdot48620/4^9>5/9$. For $0\le j\le N$, the probability of signed difference $j$ divided by $v_N$ equals
\[
 \prod_{h=1}^j\left(1-\frac{2h-1}{N+h}\right)
 \ge 1-\sum_{h=1}^j\frac{2h-1}{N+h}\ge 1-\frac{j^2}N.
\]
The difference is symmetric. Sum over $|j|<k$ and use the lower bound for $v_N$ when the right side is positive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:finite}]
As $e>8/3$ and $(8/3)^6>324$, we have $\log324<6$. Here $\Delta=0$, and
\[
 \beta<\sqrt{\frac{12\cdot324}{323\cdot2\,250\,000}}<\frac3{1250},
 \qquad B=\beta/324<1/135\,000.
\]
Lemma~\ref{lem:pair} at $k=1$ gives
$\col(T)<(324/135\,000)^2+2/135\,000=217/10\,546\,875$.
Since $\sqrt N=27\,000$, Lemma~\ref{lem:path} gives $\col(P)>1/48\,600$.
The displayed bounds differ by $1/759\,375\,000$.
\end{proof}

\section{Growing orders and distance ranges}\label{sec:large}

\begin{proof}[Proof of Theorem~\ref{th:large}]
Given $r$ and $N\ge r$, distribute the $N$ edges as evenly as possible among the arms. Then $C=\lceil N/r\rceil$.
First set $r=\lfloor(N/\log N)^{1/3}\rfloor$. For sufficiently large $N$ we have $r\ge3$ and
\[
 \beta=O\left(\sqrt{r\log r/N}\right)=o(1),\qquad
 B=O\left(\sqrt{\log r/(rN)}\right).
\]
In particular $\Delta\beta<1$. Lemma~\ref{lem:pair} yields
\[
 \col(T)=O\left(\frac{r\log r}{N}+
              \sqrt{\frac{\log r}{rN}}\right)
        =O\big((\log N/N)^{2/3}\big).
\]
By Stirling's formula $v_N\sim1/\sqrt{\pi N}$.

For the uniform comparison let $t=\sqrt N/K\to\infty$ and choose
\[
 r=\left\lfloor\frac{t^{2/3}}{(\log t)^{1/3}}\right\rfloor .
\]
Here $r\to\infty$ and $r\le N^{1/3}$ eventually. The same estimates for $\beta$ and $B$ apply. Since $K^2/N=o(1)$, Lemmas~\ref{lem:pair} and~\ref{lem:path} give, uniformly for $1\le k\le K$,
\[
 \frac{H_T(k)}{H_P(k)}
 =O\left(\sqrt N B+K\sqrt N\,r^2 B^2\right)
 =O\left(\sqrt{\frac{\log r}r}+\frac{r\log r}{t}\right)
 =O\left(t^{-1/3}(\log t)^{2/3}\right).
\]

Finally fix $r=324$ and $N\ge10^{10}$. Then $C\ge2\,250\,000$ and
\[
 \beta\sqrt C\le C^{-1/2}+\sqrt{12r/q}
 <1/1500+7/2,\qquad \beta<1/400.
\]
Since $N\le rC$, we have $B\sqrt N\le\beta\sqrt C/[18(1-\beta)]<1/5$.
For $1\le k\le\sqrt N/100\,000$ this gives
\[
 \frac{\sqrt N}{2k-1}H_T(k)
 < \frac25+\frac{2\cdot324^2}{25\cdot100\,000}
 < \frac{49}{100}
 < \frac{\sqrt N}{2k-1}H_P(k),
\]
where the path bound uses $(k-1)^2/N\le10^{-10}$.
\end{proof}

\noindent No strict reversal can persist across all thresholds for these spiders. Their diameter is at most $2C$, so $H_T(k)=1$ once $k>2C$, while the path has positive probability of distance $N$.

\section{Sharpness within the balanced class}\label{sec:sharp}
Define $b=\min\{1,\sqrt{\log r/C}\}$ and $u_k=\min\{1,kb\}$. We use
$\asymp$ for two-sided bounds with absolute positive constants.

\begin{theorem}\label{th:sharp}
For every balanced spider and every integer $k\ge1$,
\[
                 H_T(k)\asymp u_k^2+u_k/r.
\]
For example, put $a=e^{-9}/3$ and $\rho=(1-e^{-a/3})^2$.
One may take $\rho^2/1152$ and $144$ as lower and upper constants,
respectively. The lower constant is very small.
\end{theorem}
\begin{proof}
If $kb\ge1$ or $b\ge1/8$, $H_T(k)\le1\le64u_k^2$.
Otherwise $\beta\le 1/C+\sqrt{3\log r/C}\le3b$ by $r\ge3$.
Then $B\le 6b/r$ and Lemma~\ref{lem:pair} gives
$H_T(k)\le144u_k^2+24u_k/r$.

\smallskip\noindent\emph{Two long completion times.}
Run an independent rate-one Poisson process on each arm. Until one arm
remains, ignore rings on exhausted arms. The next accepted label is
uniform among positive arms. For each arm $i$ let $S_i$ be the time of
its $c_i$-th ring in this construction, continuing the clocks even after
we have stopped deleting. These times are independent gamma variables
of shapes $c_i$ and rate one. The largest gives the identity $I$ of the
remaining arm and the second largest $S$ is the stopping time of the arm
process. Ties have probability zero.

Put $L=\log r$, $\tau=C+\sqrt{CL}/4$ and $a=e^{-9}/3$. We claim that
$\Pr\{S_i\ge\tau\}\ge a r^{-3/16}$. It suffices to use the shortest
length $c$. If $c=1$, then $C\le2$ and
$\tau\le 2+\sqrt{2L}/4\le 2+1/6+3L/16$, so the exponential tail
suffices. Otherwise put $m=c-1\ge1$. For
$\tau\le s\le \tau+\sqrt m$ we have
\[
 0\le s-m\le\sqrt m(3+\sqrt{3L}/4).
\]
Using the elementary Stirling bound $m!\le3\sqrt m(m/e)^m$ and
$\log(1+x)\ge x-x^2/2$ for $x\ge0$, the gamma density satisfies
\[
  e^{-s}\frac{s^m}{m!}\ge
  \frac{1}{3\sqrt m}\exp\left(-\frac{(s-m)^2}{2m}\right)
  \ge\frac{a r^{-3/16}}{\sqrt m}.
\]
Integrating gives the claim. Split the labels into two groups, each
of size at least $r/3$. The probability that each has a completion
time at least $\tau$ is at least $(1-\exp(-a/3))^2$. In particular
$\Pr\{S\ge\tau\}\ge\rho$.

\smallskip\noindent\emph{The remaining length.}
Fix $i$ and reveal the clocks of the other arms, writing
$s=\max_{j\ne i}S_j$. Given these clocks, the event $I=i$ means the
Poisson count $Y$ on arm $i$ at $s$ is less than $c_i$. On this event
$S=s$ and $D=c_i-Y$. If $s\ge\tau$, the conditional masses $p_d$
of $D$ given the revealed clocks and $I=i$ satisfy
\[
 \frac{p_{d+1}}{p_d}=\frac{c_i-d}{s}
 \le \frac{C-1}{\tau}\le 1-b/5\qquad(1\le d<c_i).
\]
The last inequality uses $1-1/(1+x/4)=x/(4+x)$ with
$x=\sqrt{L/C}$. Extending by zero past $c_i$, we have
$p_{d+h}\le(1-b/5)^h p_d$ for $d,h\ge1$. Sum in $d$, then
integrate over the other clocks with $s\ge\tau$, weighting by the
conditional probability that $i$ wins. Summing over $i$ gives
\[
 \Pr\{D\le h\}\ \ge\ \Pr\{S\ge\tau\}\big(1-e^{-hb/5}\big)
 \ \ge\ (\rho/6)\min\{1,hb\}\qquad(h\ge1).
\]
The last step follows from concavity on $[0,1]$ and
$1-e^{-1/5}\ge1/6$.

\smallskip\noindent\emph{Two ways to be close.}
A survivor has depth at most $D$. For $k\ge3$ take
$h=\lfloor(k-1)/2\rfloor\ge k/4$. For $k=1,2$ use
$D=1$ and the probability $1/2$ of then choosing the hub as survivor.
In either case the probability of depth less than $k/2$ is at
least $\rho u_k/24$. Two independent such events give
$H_T(k)\ge\rho^2 u_k^2/576$.

Also, depths up to $h=\lceil1/b\rceil$ carry mass at least
$\rho/6$. Make the hub a singleton and on each
arm group these positive depths in consecutive blocks of length $k$,
with the last block possibly shorter. There are at most
$1+r\lceil h/k\rceil\le4r/u_k$ groups since $h\le2/b$. A pair
in one group has distance below $k$. Cauchy--Schwarz on their
masses gives $H_T(k)\ge\rho^2u_k/(144r)$. Averaging the two
lower bounds proves the theorem.
\end{proof}

\begin{corollary}\label{cor:opt}
Let $\mathcal S_N$ denote the balanced spiders on $N$ edges with
at least three arms. For $1\le K=o(\sqrt N)$ and $t=\sqrt N/K$,
\[
 \min_{T\in\mathcal S_N}\ \max_{1\le k\le K}
 \frac{H_T(k)}{H_P(k)}
 \asymp t^{-1/3}(\log t)^{2/3},\qquad
 \min_{T\in\mathcal S_N}\col(T)\asymp(\log N/N)^{2/3}.
\]
\end{corollary}
\begin{proof}
Theorem~\ref{th:large} gives both upper bounds. For the first lower
bound use $k=K$ alone. The path has
$H_P(K)\le(2K-1)v_N=O(1/t)$. If $Kb\ge1$, Theorem~\ref{th:sharp}
gives a ratio $\gg t$. Otherwise $b^2=(\log r)/C$ and
$C\le2N/r$, so the ratio is at least a constant times
\[
             \frac{r\log r}{t}+\sqrt{\frac{\log r}{r}}.
\]
Set $R=t^{2/3}/(\log t)^{1/3}$. For $r\ge R$ the first term is
at least $R\log R/t$. For $3\le r\le R$ the second is at least
$\sqrt{(\log R)/R}$. Both estimates have the required order as
$t\to\infty$. Taking $K=1$ and using $v_N\asymp N^{-1/2}$ gives
the collision estimate.
\end{proof}

\section{Checks and scope}

The public Lean proof~\cite{proof} establishes the reversal at $k=1$ by construction. Theorem~\ref{th:sharp} and Corollary~\ref{cor:opt} rely on the proofs above.
An unpublished Lean development takes clock, convolution and binomial
laws as hypotheses. It does not identify these laws with leaf deletion
or certify the displayed numerical constants.

For a separate finite check, we enumerated unlabelled trees by adding a leaf and identifying isomorphic rooted encodings. For each candidate survivor the recursion averages its probability over deletions of all leaves, assigning zero if the candidate itself is deleted. Exact rational arithmetic gives $H_T(k)>H_P(k)$ in all $25\,553$ comparisons over $2\,275$ non-paths of orders $4$ through $13$ and $1\le k\le N$. This agrees with the small-order evidence in~\cite{drake}.

A second check compared the arm recursion with a continuous-time calculation. Give every active arm an independent unit-rate Poisson process and keep arm $i$ active. The other completion times are independent gamma variables of integral shapes $c_j$ and rate one. If $F$ is the distribution function of their maximum, independence gives
\[
 \Pr\{Y=x\}=\int_0^\infty e^{-s}\frac{s^x}{x!}\,dF(s),
 \qquad F(s)=\prod_{j\ne i}\left(1-e^{-s}\sum_{h=0}^{c_j-1}\frac{s^h}{h!}\right).
\]
Termwise integration agreed with the discrete computation for $806$ coefficients in $150$ small distinguished-arm cases. Neither finite check is needed for the proofs.

\paragraph{Author contributions and use of AI.}
Xiao Yichen selected the problem, organized and directed the research, maintained the project, managed verification and oversees dissemination. The author personally checked only parts of the work.

AI systems developed the mathematics and wrote the paper. Xiao Yichen manages the public project under the GitHub account Ranbaixin. The repository credits OpenAI Codex with mathematical and Lean work~\cite{proof}. OpenAI Codex also developed the extensions, including the matching lower bounds for balanced spiders, and carried out the finite checks and exposition. No independent human peer review is claimed.

\medskip
{\small\noindent\textbf{License.}
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
for the article and its LaTeX source only.\par}

\end{document}